\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,tikz,fancyhdr,microtype}
\usepackage[margin=.92in,headheight=15pt]{geometry}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17384E}
\definecolor{sea}{HTML}{006B64}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,pdfauthor={Joshua Wicoff},pdftitle={The maximum number of strict membership patterns for seven congruent squares}}
\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\color{sea} OPEN INQUIRY\quad /\quad DISCRETE GEOMETRY\hfill 27 DECEMBER 2026}\par
{\color{sea}\hrule height 1pt}\vspace{9pt}
{\raggedright\fontsize{21}{24}\selectfont\bfseries\color{ink}The maximum number of strict membership patterns for seven congruent squares\par}
\medskip
{\large\bfseries Joshua Wicoff}\quad Independent Researcher\hfill
\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par
{\small\sffamily Preprint\enspace /\enspace Version 1.0\enspace /\enspace Computer-assisted proof}\par

{\small \textbf{Abstract.} Seven congruent squares in the Euclidean plane can realize at most 117 of the 128 possible inside/outside patterns, and this bound is attained. The squares may rotate and translate independently. We count each pattern once, even when its points form several disconnected regions. An integer construction establishes the lower bound. Removing one of these squares leaves all 64 patterns on six squares, so the largest independent family of congruent squares has size six. For the upper bound we show that any arrangement realizing at least 118 patterns admits a radial sweep with at most three units of slack in a weighted counting inequality. We enumerate the resulting cyclic orders and exclude the surviving cases by exact geometric inequalities.\par}

\section{The question}

How many different answers can a point give to seven questions of the form “Are you inside this square?” Points on a boundary are excluded. A pattern is the resulting string of seven bits, also called a word. For example, two points outside all seven squares give the same word even if no path joins them without crossing a boundary.

\textbf{Theorem.} Let $M$ be the largest number of distinct strict membership words of seven labeled congruent squares of positive side length in the Euclidean plane. Then \textbf{$M = 117$}.

The squares may coincide. Both the all-inside and all-outside words count when present. Write $N$ for the count of a particular arrangement. We code outside as 1 and inside as 0. Complementing all seven bits gives the usual membership convention without changing the number of words.

An independent family in the sense of Grünbaum realizes every word. The theorem gives a shortfall of exactly eleven at seven squares. It also rules out an independent family of any greater size, since restricting such a family to seven labels would realize all 128 words. Seamons reports an independent family of six congruent squares and bounds the maximum size of such a family between six and seven. Section 2 gives a direct six-square witness as part of the extremal arrangement. Together with the upper bound, this settles the choice between six and seven. The connected-region requirement in the Venn diagram problem is a different condition.

\textbf{Proof strategy.} The lower bound needs only seven triples of integers and a finite grid. For the upper bound, imagine a ray rotating about a point inside every square. Reading the squares in the order in which the ray exits them gives a chain of nested outside sets. A crossing changes one member of that chain. As in the radial permutations of Mamakani and Ruskey, adjacent exchanges track these changes. Here a quarter turn takes the side normal of each square to the next normal of that same square. We exploit this order to count the exchanges and then test whether the lines that would produce them can coexist. The author’s companion manuscript on seven rectangles also uses a rotating ray and a score on membership patterns. Here we track repeated and absent patterns and use equal side lengths to rule out every surviving order at the threshold of 118. The proof below is self-contained.

\clearpage
\section{A construction realizing 117 patterns}

Use half-side $d = 288$. Each row in the program gives a center ($x$,$y$) and an integer $t$. Set $a = d^{2}- t^{2}$, $b = 2dt$ and $w = d^{2}+t^{2}$. The vectors (a,$b$)/$w$ and ($- b$,a)/$w$ form an orthonormal basis since $a^{2}+b^{2} = w^{2}$. The square has side length 576 and its sides are parallel to these axes.

For a test point ($X$,$Y$) put $p = X- x$ and $q = Y- y$. The quantity below is negative inside the square, positive outside and zero on the boundary.

\[
G=\max\{|ap+bq|,\ |aq-bp|\}-dw.
\]

The following JavaScript program keeps one integer witness for each distinct word. The first row supplies the least significant bit. All intermediate integer magnitudes are below  $2^{28}$, since $|p|$, $|q| \leq  637$ and $|a|$, $|b|$, $w \leq 96{,}169$. The bit operations use only seven bits.

\begin{minipage}{\linewidth}\small
\begin{verbatim}
const d = 288;
const squares = [
  [45,-25,59], [2,-12,-84], [-16,10,115], [13,3,-104],
  [-44,51,-42], [39,35,-35], [-33,-61,69]
];
const tests = squares.map(([x,y,t]) =>
  [x,y,d*d-t*t,2*d*t,d*(d*d+t*t)]);
const first = new Map();
for (let X = -576; X <= 576; X++) {
  scan: for (let Y = -576; Y <= 576; Y++) {
    let mask = 0;
    for (let i = 0; i < 7; i++) {
      const [x,y,a,b,h] = tests[i];
      const p = X-x, q = Y-y;
      const g = Math.max(Math.abs(a*p+b*q), Math.abs(a*q-b*p))-h;
      if (g === 0) continue scan;
      if (g > 0) mask |= 1 << i;
    }
    if (!first.has(mask)) first.set(mask, [X,Y]);
  }
}
if (first.size !== 117) throw Error("unexpected count");
console.log(first.size);
\end{verbatim}
\end{minipage}

The program prints \textbf{117}. In order of increasing number of outside bits, the counts are 1, 7, 19, 31, 30, 21, 7 and 1. The grid omits masks 7, 17, 21, 23, 24, 38, 88, 89, 90, 102 and 120. Across 117 witnesses and seven squares, the least value of $|G|/w$ is $28/86425$, for mask 62 at ($- $175,$- $243) in the first square. The 117 distinct strict witnesses prove $M \geq  117$. No assumption that the grid finds every word is needed.

\textbf{Corollary.} The maximum size of an independent family of congruent squares is six. Delete the fourth square, centered at (13, 3). Each word on the other six squares has two possible extensions to seven bits, differing only in the bit of weight 8. No two masks in the list of omissions differ in that bit alone. Thus at least one extension of each of the 64 words has a strict grid witness. The theorem rules out an independent family on seven or more squares.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.0036in,y=.0036in,line width=.85pt,line join=round]
\definecolor{sq1}{HTML}{125570}\draw[sq1] (196.55281458,353.04727799) -- (-333.04727799,126.55281458) -- (-106.55281458,-403.04727799) -- (423.04727799,-176.55281458) -- cycle;
\definecolor{sq2}{HTML}{B53D21}\draw[sq2] (399.67040000,76.01280000) -- (-86.01280000,385.67040000) -- (-395.67040000,-100.01280000) -- (90.01280000,-409.67040000) -- cycle;
\definecolor{sq3}{HTML}{08795F}\draw[sq3] (-5.58134118,417.16022835) -- (-423.16022835,20.41865882) -- (-26.41865882,-397.16022835) -- (391.16022835,-0.41865882) -- cycle;
\definecolor{sq4}{HTML}{7550A3}\draw[sq4] (418.55904437,40.54812287) -- (-24.54812287,408.55904437) -- (-392.55904437,-34.54812287) -- (50.54812287,-402.55904437) -- cycle;
\definecolor{sq5}{HTML}{B27807}\draw[sq5] (314.25584360,244.75435614) -- (-237.75435614,409.25584360) -- (-402.25584360,-142.75435614) -- (149.75435614,-307.25584360) -- cycle;
\definecolor{sq6}{HTML}{2979BA}\draw[sq6] (387.59808243,245.63564970) -- (-171.63564970,383.59808243) -- (-309.59808243,-175.63564970) -- (249.63564970,-313.59808243) -- cycle;
\definecolor{sq7}{HTML}{A52E69}\draw[sq7] (93.22349923,326.24104669) -- (-420.24104669,65.22349923) -- (-159.22349923,-448.24104669) -- (354.24104669,-187.22349923) -- cycle;
\end{tikzpicture}
\caption{The seven squares from the integer triples. Each outline has side length 576. The count uses strict signs at witness points, including points in very narrow regions.}
\end{figure}

An independent exact check sorts the 28 corners and 158 boundary crossings by direction from the origin, which is interior to all seven squares. In each intervening angular interval the exit order is constant. Taking its prefixes gives exactly the same words. The reason this procedure works is given next.

\section{From an arrangement to a cyclic order}

Suppose $N \geq  118$. If the open interiors have no common point, planar Helly gives $k \leq  3$ of them with empty intersection. At least $2^{7-k}\geq16$ words would require all those labels inside, a contradiction. To use closed Helly instead, if all triples meet, choose a common interior point for each triple. Shrink all squares slightly while keeping these finitely many memberships. The shrunken closed squares meet and their common point is strictly inside all original squares.

Retain one off-boundary point per word. Its maximum signed violation over each square’s four inequalities is nonzero. This maximum is continuous in all parameters, even if two sides tie for the maximum. Preserve the signs at all witnesses in one neighborhood. Choose orientations pairwise distinct modulo $\pi /2$. For fixed angles, a corner on a foreign supporting line and a concurrence of lines of three owners are proper affine conditions on translations. Moving the last line alone breaks either. Avoid this finite union of proper affine subspaces. The common interior survives, and the new $N$ is at least the old $N$. Equality need not hold. For example, separating initially coincident squares slightly can add words. Here all we require is the inequality $N \geq  118$.

Choose $O$ in the common interior away from the finitely many lines through two distinct corners or crossings, including mixed pairs. Convexity gives exactly one exit per square on any ray from $O$. A ray is ordinary if it misses all corners and boundary crossings. On an ordinary ray every prefix of the exit order gives a strict outside word. Conversely, an off-boundary witness can move in its open sign region onto an ordinary ray. This includes a witness at $O$ or a point on a ray with a tied exit. Generic events are either an isolated corner or a proper crossing of two boundaries. At the latter the tied positions are adjacent. No convention at a tie supplies an extra word.

Index the outward normals by increasing lifted angles $\alpha _{i}$, with $\alpha _{i+7} = \alpha _{i}+\pi /2$. Label owners by residues modulo seven, which is a permutation of the given labels. At ray angle $\theta$, each active normal faces the ray since its support $h_{i}$ from $O$ is positive. All active lifts lie within 13 index steps, as 14 steps separate antipodes and all lie in one open semicircle. On a side the exit distance is $h_{i}/\cos$($\theta - \alpha _{i}$), with logarithmic derivative $\tan$($\theta - \alpha _{i}$). A smaller normal angle gives the larger derivative. Consequently a crossing ordered by increasing exit distance must change an increasing pair $x < y$ to $y$,$x$ as $\theta$ increases. The four corners are seen in boundary order from $O$. Each corner advances the active side by seven at unchanged rank. Each owner turns four times and advances by 28 in one circuit.

At cut $j$ only a swap of positions $j$ and $j+1$ changes the $j$-set of owners. Its direction $x\to y$ increases the sum of the first $j$ lifts by $y- x$. A turn in these positions adds seven. All increases sum to $28j$ because the ending list at the same ordinary ray is the initial list plus 28 entrywise. This includes the closing seam even when the rank order at an earlier event has not yet recurred. At a varying cut each maximal cyclic run ends in one departure, regardless of the starting ray. If $h$ owners ever come first, every nonempty outside word contains one of them. At least $2^{7-h}-1$ words are absent, so $h \geq  4$. A constant cut of size two through five loses at least 20 words. In particular all four scored cuts vary.

\section{Counting absent and repeated words}

Score every departing prefix at cuts one to three. At cut four score all except the seven consecutive four-sets of owners modulo seven. Call these seven four-sets free. The scored catalogue has $7+21+35+28 = 91$ types. The other 37 are the two extremes, seven consecutive fours, 21 fives and seven sixes. Let $S$ count scored departures. $R$ is the sum, over scored types present, of the number of their cyclic runs minus one per type. A type occurring in three runs costs two. $U$ counts absent unscored words. With $F$ the number of distinct consecutive fours and $N_{j}$ the number of $j$-words, we have

\[
\begin{aligned}
N&=37+S-R-U,\qquad b=84-S,\\
b+R+U&=121-N\le3,\qquad S-R\ge81,\\
F+N_5+N_6&\ge35-(3-b)+R.
\end{aligned}
\]

Missing scored types already reduce $S- R$. They receive no second debit. With one unscored omission allowed, six free fours require all 21 fives, whereas seven require at least 20. With two omissions even five free fours might suffice. Once $b \geq  0$ is known, a constant six-cut would lose six unscored types and is impossible too.

\section{A weighted graph for the sweep}

Normalize the ordered active indices by subtracting their minimum. There is one zero and one choice of $i$ or $i+7$ for each $1 \leq  i \leq  6$. The 64 choices and 7! orders give 322,560 vertices. Include every adjacent increasing swap and each turn from a value below seven, renormalizing afterwards. A larger value turning would span at least 14 with the unchanged minimum. Relabeling by a common shift preserves score. Thus the physical sweep gives a closed graph walk. There are 2,257,920 directed arcs.

Let $Q_{j}$ count turns in position $j$. Give a turn weight $w = 4$,4,3,1 at positions one through four respectively and zero elsewhere. Swaps have zero weight. The charge is three minus $w$ at a turn and minus the departing score at a swap. Starting all potentials at zero, lower $p(v)$ to $p(u)+\mathrm{charge}$ on $u\to v$ whenever smaller, until stable. The program checks each resulting $c = \mathrm{charge}+p(u)-p(v)\geq0$ directly. The minimum potential is $- $27. Each of seven squares turns four times in a full sweep. The 28 turns therefore contribute 84 minus the sum of their weights. The potentials telescope, so summing around the circuit gives

\[
b=\sum c+4Q_1+4Q_2+3Q_3+Q_4\ge0.
\]

Consequently $Q_{1} = Q_{2} = 0$, $0 \leq  b \leq  3$. Use digits $bz$ where $z = 0$ through $b$ means $Q_{3} = 0$ and $Q_{4} = z$. Mode 34 means $Q_{3} = 1$ and $Q_{4} = 0$. This is the eleventh case and cannot be dropped. The remaining cost budget is $s = b- 3Q_{3}- Q_{4}$. In particular a physical circuit uses exactly $s$ in $c$. An allowance of at most $s$ is safe.

Repeatedly remove vertices without a remaining incoming or outgoing arc of $c+w = 0$. The 15,552 vertices left contain every zero-cost circuit. A qualifying circuit visits this core. To prove it, compute a maximum score bound on paths entirely outside it. Start all vertices at score zero and close under zero arcs by maximization. Twice in succession allow one unit arc on a copy of the previous bounds and close again. The checked maxima with at most zero, one and two unit arcs are 31,35,45. Here “unit” refers to $c+w$. From any outside circuit of positive total cost at most three delete an arc of largest cost. The opened path has zero-cost arcs and at most two unit arcs. Two arcs costing at least two each would already exceed three. Reinstating the deleted arc would give score at most 46, contradicting $S \geq  81$.

From the core compute forward and backward minimum $c$ costs for each exact early-turn resource, ignoring costs over three. Use only allowed positions. Retain an arc if some split of the prescribed turns around it, counting the arc itself once, has total minimum cost at most $s$. A circuit cut at a core visit witnesses every retention test. The paths before and after the arc may use different core endpoints in the relaxation. With one third turn its position is on the arc, before, or after. It is never treated as four fourth turns.

The retained graph has maximum first increment nine except in mode 20, where it is eleven, and modes 30 and 31, where it is twelve. We use the full set of retained increments in each mode.

\section{Enumerating the starting sequences}

Start at a first departure and shift the numbering so its outgoing normal is zero. Record the positive first increments up to and including the closing one. The increments sum to 28. Since there are no first-position turns, the outgoing lifts are the successive partial sums starting at zero and stopping before the final 28. No increment is seven because two different owners swap. If $k$ first runs use $h$ owners, their excess is $e = k- h$. In particular $k \leq  10$. The sequence of gaps is reduced to the least cyclic rotation in either direction. Reflection reverses the circle and normal order together, sending $x\to y$ to $-y\to -x$ up to translation. It interchanges arrival and departure but preserves each cyclic run count. This justifies the reduction even with repeated owners. Arbitrary permutations of their occurrences are not allowed.

Between successive first swaps $x\to y$ and $y\to z$, the second position must move from $x$ to $z > x$. At the seam add 28 to the lifts on the next circuit. No intervening first swap is available to move the second position. Even a return to the same owner requires movement. There are no second-position turns. Hence a pair departure with owners of $x$ and $y$ occurs in that interval. The first such departure in each of the $k$ intervals ends a separate mandatory run, even if its unordered pair agrees with a previous one. Write $f$ for $k$ minus the number of distinct neighboring unordered owner pairs. Require $e+f \leq  3- b$. This test is a lower bound only. Actual pair excess is later counted afresh.

For any first swap longer than seven, omit lists using the opposite side of either endpoint at any first exit. Such an exit must be in both squares. The incidence inequality below rules this out for each opposite side, including when one owner occupies several separate first runs. Enumerate all sequences from the retained first increments with these restrictions. Extension is stopped only for an impossible remaining sum or a monotone excess violation, or if an increment is smaller than the first. The additional forbidden sides $x+7$ and $y- 7$ at a long first swap $x\to y$ lie strictly in the gap anyway. Hexadecimal letters denote increments above nine.

Each mode and canonical string is one integrated start, covering all $R$ with $e+f \leq  R \leq  3- b$. For exactly 118 the quota is $U = 3- b- R$. For the direct bound this is an upper allowance. Distributing $3- b$ among four excesses and $U$, with 1,2,3,5 turn regimes at $b = 0$,1,2,3, gives $35+30+15+5 = 85$ rows. The ten ($S$,$R$,$U$) budgets appear by reading each nonempty column $R$ at each $b$. Repeating a starting string for a different $R$ does not create an additional integrated traversal.

\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular}{@{}lrrrrr@{}}\toprule
Mode & Starts & R = 0 & R = 1 & R = 2 & R = 3 \\
\midrule
00 & 20,526 & 399 & 1,892 & 7,267 & 20,526 \\
10 & 7,267 & 399 & 1,892 & 7,267 & 0 \\
11 & 7,267 & 399 & 1,892 & 7,267 & 0 \\
20 & 3,233 & 821 & 3,233 & 0 & 0 \\
21 & 1,892 & 399 & 1,892 & 0 & 0 \\
22 & 1,892 & 399 & 1,892 & 0 & 0 \\
30 & 983 & 983 & 0 & 0 & 0 \\
31 & 983 & 983 & 0 & 0 & 0 \\
32 & 399 & 399 & 0 & 0 & 0 \\
33 & 399 & 399 & 0 & 0 & 0 \\
34 & 399 & 399 & 0 & 0 & 0 \\
\midrule
Total & 45,240 & 5,979 & 12,693 & 21,801 & 20,526 \\
\bottomrule\end{tabular}\end{center}

The 45,240 starting sequences, counted separately by mode, give 60,999 entries when we distinguish the permitted values of $R$. Thus the last four columns can count the same start several times. A separate census enumerating subsets of the 28 lift positions containing zero and reading off consecutive spacings recovers the gap lists.

\section{Why the enumeration retains every possible sweep}

Represent an event by (A,$x$,$d$), where A is the set of earlier active normals modulo 28, $x$ is the outgoing normal and $d$ is the positive increment. A corner is distinguished by $d = 7$. At cut $j = 1$,\ldots{},4 take the interval after a swap up to the next swap at that cut. Call the position $j+1$ the child. Include only the opening swap in the interval charge, along with all intervening events. The child starts at $x$ and ends at the incoming side of the closing swap. The first $j$ normals just after opening are A with $x+d$ adjoined. Within the interval, internal swaps only reorder this set. Earlier turns update it. Child changes are strictly increasing swaps or advances by seven.

At least one of the $j$ prefix normals stays fixed. There are no earlier turns for $j \leq  2$, at most one for $j = 3$, and at most three for $j = 4$. Every child value throughout the interval is within 13 steps of the fixed normal, so the child rise is between zero and 26. This determines its lift from its residue even at the seam. Store the visited offsets after every child change, and for each earlier turn store the old normal and contemporaneous child offset in order. A jump of seven in one step is a turn. Several swaps totaling seven are distinct. An earlier turn can occur before the first visit, after the last visit, or with no visits at all. To reconstruct each child event apply all preceding markers at the current offset, replacing their indicated normals by their successors. A marker after the last move affects the endpoint but no child event.

From all opening arcs follow every retained graph continuation until the next swap at that cut, with the available cost and marker bounds. No infinite continuation is needed. With a prefix normal fixed, all lifted entries are bounded, turns increase their sum, and each intervening increasing adjacent swap increases the inversion count. A memo key comprises the opening shape, current normalized vertex, visits and ordered markers. The highest visit, or zero, fixes the child offset, so subtracting its current normalized entry recovers the shift. The remaining continuations depend on this data. Propagate every improvement to cost or enlargement of the higher-word union. Each propagation can use the full union and the least cost so far, since both relax the tests.

For each endpoint pair and trace keep the minimum $c$ cost, and at $j = 3$,4 also union the size-five and size-six masks seen over the interval. Taking the cost from one path and masks from another can leave unrealizable possibilities. It cannot remove a physical one. The intervals at one cut partition the circuit, so sum costs within a cut only. Every ordinary-ray higher word occurs at some state between opening and closing. Swapping at cuts three or four does not alter the five- or six-prefix. Either complete cut therefore supplies an upper pool of the higher words. Only after covering the whole circle may we intersect the two pools.

Translate every trace through the 28 phases. Build lists of options in descending order $j = 4$,3,2,1. For each slot between two parent swaps, carry the child’s event list, the interval cost and the higher masks if present. Check the event implications below, count the child turns and scored departures, and require an available further list between consecutive child swaps when needed. This recursion starts with fifth-position options between fourth swaps. Join neighboring selected lists through the next child swaps even if one or more intervening lists contain only turns or are empty. Include the closing join. A child turn records geometry and rise but contributes no departing word. A slot with no child change can still carry earlier turns or higher words. A prefix equality shortcut is valid only if there is no possible earlier turn at that cut. Otherwise the full endpoint event is used.

Select paths cyclically. Reject only on necessary conditions, using minima and maxima for remaining costs, turn counts and score, and unions for available words. For actual scored masks $X_{i}$ with occurrence counts $n_{i}$ the excess is $\Sigma n_{i}- |\cup X_{i}|$. Let $P_{i}$ be the intersection of possible scored masks at a slot, and $a_{i}$ the minimum internal excess there. A lower bound for the combined excess is

\[
\sum_i (|P_i|+a_i)-\left|\bigcup_i P_i\right|.
\]

Indeed the cross-slot excess $\Sigma |X_{i}|- |\cup X_{i}|$ cannot decrease on enlarging a set. Substitute actual choices as made, or use just the compulsory masks as reservations and ignore unused minimum excess. A mask forced in two slots reserves two occurrences and only one distinct type. At the end the calculation of $R$ is exact. Add valid lower bounds from distinct ranks. Free fours never cost excess. With $h$,$p$,$c$ distinct scored words in the first three ranks require $h+p \geq  18$ and $h+p+c \geq  53$ by the remaining type caps. When $h = 4$ the triple of never-first owners is impossible, strengthening the first test by one.

At a completed fourth selection require total score $84- b$, the prescribed turn counts and $R \leq  3- b$. Require at least $28- m$ distinct higher words where $m = 3- b- R- 7+F$. In each fifth slot an option must fit its cost together with the minimum of every other slot and permit this coverage with their possible words. This uses one slot’s own pool combined with the union of the other slots, never its discarded alternatives. Test its facts against the current closure. Delete failed options, reject empty slots and add only implications common to all surviving options. Repeat until stable or until stopping leaves a relaxation. A sign common to a group can also reject the whole group. An available-mask union is never taken as proof of simultaneous coverage.

Follow the hypothetical physical choices. The cut after the last selected slot is joined back to the first even if the recursion began at the shortest list. Every local option is present by descending induction, every required join exists and every pruning inequality holds. Selecting those options in increasing rank therefore reaches a completed order unless a contradiction has already ruled out that prefix of the search. No converse assertion that an accepted projection lifts to real squares is required.

\section{From orders to geometric contradictions}

Scale the common half-side to one. Write $n_{i}$ for the unit outward normal, $c_{i}$ for its owner’s center relative to $O$ and $w_{i} = n_{i}\cdot c_{i}$. For determinants of rows ($n_{i}$,$u_{i}$) on triples of indices use $D$,$W$,$V$,$C$ respectively when $u_{i} = 1+w_{i}$, $w_{i}$, $w_{i}- w_{i+7}$, 1. A superscript + adds seven to all indices. Rotation preserves the two normal columns’ oriented area. Opposite rows in $W$,$V$ differ by a minus sign. For a cyclic triple of distinct normals $C$ is positive by strict convexity. Linearity gives

\[
D=C+W,\quad C^+=C,\quad W^{++}=-W,\quad V=D-D^+=W-W^+,\quad V+V^+=2W.
\]

Use the 3,276 increasing $D$ triples on 28 normals and 364 each of $W$,$V$ on 14 indices. Order the triples lexicographically within the three consecutive families $D$,$W$,$V$. A sign in this array of 4,004 positions is proved positive, proved negative, or unknown. No strict sign follows from an unknown. $W$ or $V$ may vanish.

\textbf{Slacks.} Put $s_{ij} = \sin$($\alpha _{j}- \alpha _{i}$) and $S_{ij} = |s_{ij}|$. At point $P$ let $\delta _{i} = 1+w_{i}- n_{i}\cdot P$. Subtracting a combination of the first two columns from the last gives $D(i,j,k) = \delta _{i}s_{jk} + \delta _{j}s_{ki} + \delta _{k}s_{ij}$. At $O$ all slacks are positive, settling 1,092 triples whose cyclic index gaps are all at most 14. At a crossing or turn both incident slacks vanish. Earlier active sides have negative slack since their ray exits precede $P$. Their opposites have positive slack. All nonincident sides of the incident or later owners have positive slack. Other unknown slacks can be ignored when their coefficient is zero. Terms all weakly of one sign, with one strict, force a strict determinant.

\textbf{Side incidence.} An earlier active side meets every square of a different owner not yet exited, using its exit point and convexity. Each incident side meets those squares at $P$. Now take earlier or incident side a and incident side $b$ from different owners with $7 < b- a < 21$ modulo 28. The value 14 is excluded by distinct ownership. Write $n_{a}$ = $- s$ $n_{b}+c$ $v$ with $s$,$c > 0$ and $c < 1$. The neighboring normal $v$ is $b- 7$ for a difference below 14, $b+7$ otherwise. For $Q$ in square $b$, $n_{b}\cdot $($P- Q$) $\geq $ 0 and $|v\cdot(P-Q)|\leq 2$. Thus $n_{a}\cdot $($P- Q$) $\leq $ $2c < 2$. The side opposite a would require at least two. Moreover at $Q$ in both squares, $c$ $v\cdot $($Q- P$) $\leq $ 0, strictly if a was earlier. When a is incident the crossing is proper, so $P$ lies strictly below side $v$. Even at a corner of $b$ the earlier-side strictness suffices. Hence side $v$ cannot meet square a. Conflicting incidence requirements are impossible.

\textbf{Line orders.} Let $E$ denote any of these four determinants. Orient anchor $i$ by its counterclockwise unit tangent and start at $u_{i}$ $n_{i}$. For nonparallel intersections, direct substitution in the line equations gives

\[
t_j=\frac{u_j-u_i\cos(\alpha_j-\alpha_i)}{s_{ij}},\qquad E(i,j,k)=s_{ij}s_{ik}(t_k-t_j).
\]

Use strict transitivity at each anchor and the determinant identities above to propagate signs. For instance, two terms of the same sign in a three-term zero sum force the opposite sign on the remaining term after positive factors are taken into account. $W$ positive implies $D$ positive, and $D$ negative implies $W$ negative for a cyclic triple. The actual implication table was also checked by symbolic expansions. Incomplete propagation can leave more possibilities.

\textbf{Product certificates.} If $t_{p}$ lies strictly between $t_{j}$ and $t_{k}$, the ratio of the whole segment to the first part is

\[
\frac{|E(i,j,k)|S_{ip}}{|E(i,j,p)|S_{ik}}=\frac{|t_k-t_j|}{|t_p-t_j|}>1.
\]

The two coordinate increments $t_{p}- t_{j}$ and $t_{k}- t_{p}$ must agree strictly in sign. For $C$ their order is the order of the half-angle tangents on the principal interval about $i$. From $W+C = D$, $V+D^{+} = D$ or $V+W^{+} = W$, two summands on the same side of a signed zero sum yield a larger magnitude equal to the sum of their magnitudes. Also $W < 0$ on a cyclic triple gives $|D^{++}| = |C- W| > |D|$. Use the latter as a multiplied inequality until nonzero denominators are justified.

Normalize determinant magnitudes by two. A $D$ or $C$ triple with an antipodal pair reduces to the absolute sine from a member of the pair to the third index. $W$,$V$ magnitudes fold modulo 14. Absolute full sines use the shorter arc modulo 14. Angles increase strictly on lifting but need not be equally spaced. The positive sine determinant identity for $i < j < k < l < i+14$ is

\[
S_{ik}S_{jl}=S_{ij}S_{kl}+S_{il}S_{jk}.
\]

Divide by either positive summand for another strict ratio. Use strict sine increase under arc inclusion up to a quarter turn, with shorter-arc starting indices reduced modulo seven. In the half-angle version let $H_{ij}$ be the absolute sine of half the angle difference and write $z = H_{i,i+7} = 1/\sqrt{2}$ locally, independent of the turn-mode digit. Use the same identity on halved angles with span below 28, and increase through 14 steps. The reciprocal of a full sine on fewer than seven positive steps is also strictly above one. Double angle and the sum of the three cyclic sines give

\[
S_{ij}=z^{-2}H_{ij}H_{j,i+14},\qquad |C(i,j,k)|/2=z^{-2}H_{ij}H_{ik}H_{jk}.
\]

If $T = A+B$ for positive A,$B$, one can instead use the weak inequality $z^4(T/A)(T/B)\geq1$ by $(A-B)^2\geq0$. Check that both pieces belong to the same segment, signed addition or sine identity. Every certificate has at least one strict row. Expand the ratios with positive integer weights. Every determinant power must cancel and all remaining sine powers must be nonnegative. The magnitude on the larger side of each elementary comparison is strictly positive. Cancellation makes every potentially zero source magnitude a target somewhere, so multiplying the ratios is legitimate. Since sines have magnitude at most one, the product is at most one yet strictly greater than one.

\textbf{Symmetries.} Relabel by cyclic shift or reflection of the normals. Reflection $J$ reverses orientation in $D$,$W$ and sends $V$ to $-W(J)+W(J-7)=-V(J+7)$ on each triple. The extra seven is essential. The checker maps every signed hypothesis, including row permutations and antipodes. Here $J$ sends $i$ to a fixed offset minus $i$. The $V$ rule follows by subtracting the two reflected $W$ terms and using $W(J- 7)$ = $- W(J+7)$. A pair of signed literals must have equal nonzero signs. A zero literal in a certificate denotes the positive constant. This convention never turns an undetermined sign into a premise.

\textbf{Signed-distance identities.} For nonparallel $i$,$j$ write

\[
T_{ij}=\frac{s_{ij}}{1+n_i\cdot n_j},\qquad P_{ij}=\frac{n_j\cdot(c_j-c_i)}{s_{ij}}.
\]

$T$ is a signed half-angle tangent. It reverses under transposition, agrees under a common quarter-turn and equals one at a positive quarter-turn. $P$ vanishes on one owner. Shifting its first index by 14 negates it, shifting its second by 14 leaves it unchanged. In the $W$ formula expand $n_{j}$ in the orthonormal basis $n_{i}$,$n_{i+7}$. The anchor constant is $n_{i+7}\cdot c_{i}$. Substitution now gives anchor coordinates up to a common additive constant as $T+P$, $P$ and $P- P^{+}$ in $D$,$W$,$V$ respectively.

On a pairwise nonparallel triple, take the three cyclic versions of sign($s_{ij}s_{ik}$)($t_{k}- t_{j}$). Together they are the common factor $E(i,j,k)/|s_{ij}s_{jk}s_{ki}|$ times ($S_{jk}$,$S_{ki}$,$S_{ij}$). The latter three are half the side lengths of a nondegenerate triangle on the circle at doubled angles. Thus each cyclic expression and each sum of two minus the third has the strict sign of $E$ when known. A difference has that sign if the positive elementary angular gaps of one shorter arc properly contain those of the other, modulo seven. The arcs are at most $\pi /2$. Unconditional positive expressions come from one, positive elementary $T$, strict tangent superadditivity by tangent addition for total span below $\pi$, and the increase of $\tan$($x/2$) over an interval of fixed positive length as that interval moves right within (0,$\pi$). The last fact is strict convexity. For $0 < a$,$b$ with $a+b < \pi$ the addition formula has denominator $1- \tan$($a/2$)$\tan$($b/2$) between zero and one.

Require a positive integer weight for each unconditional expression used, and the strict determinant sign of the weight on every signed expression used. Their weighted sum is strictly positive. Verify that every coordinate coefficient vanishes identically, a contradiction. No independence assumption on the coordinates is needed.

The signed-distance checker regenerates 28,351 linear forms. Its 113 certificates use 12,042 weighted entries in total. The verification uses integer arithmetic. The choice of weights can be made separately from the check.

\subsection*{A contradiction that can be checked by hand}

Here is primary test 2206, ordinary product 1234. At mode 00, start 16156, gaps 133453144, it closed nine groups. In all nine groups the known positive entries were $W(6,7,8)$, $D(6,7,8)$, $D(4,6,8)$, $D(4,7,8)$, $D(14,15,16)$, $D(0,1,3)$ and $D(21,22,24)$. Known negative entries were $D(4,8,9)$, $D(7,8,9)$, $V(7,8,9)$, $V(8,9,10)$, $V(7,8,10)$ and $D(20,22,24)$. These are strict signs inferred under the hypothesis that a physical extension exists.

Let $X_{1}$ through $X_{7}$ be, in order, the absolute values of $D(20,21,22)$, $D(6,7,8)$, $D(4,7,8)$, $D(7,8,9)$, $V(7,8,9)$, $V(7,8,10)$, $D(21,22,24)$. Put $a = S_{8,6}$, $b = S_{8,4}$, $c = S_{8,9}$, $d = S_{8,10}$. These are positive absolute sines.

\[
X_1 < X_2 < X_3\,a/b < X_4\,a/c < X_5\,a/c < X_6\,a/d < X_7\,a/d < X_1.
\]

First, $|C+W|$ exceeds $|C- W|$ at (6,7,8) since $C$ and $W$ are both positive there. For the fourth inequality use $V = D- D^{+}$ at (7,8,9). For the sixth, $D(21,22,24)=-V(7,8,10)+D(0,1,3)$. For inequalities two, three, five and seven respectively use line orders (system, anchor, first, middle, last) = ($D$,8,7,6,4), ($D$,8,7,4,9), ($V$,8,7,9,10) and ($D$,22,21,24,20). The sign list makes both consecutive coordinate differences negative in the first three and positive in the last. In the last ratio $S_{22,24} = d$ and $S_{22,20} = a$. The chain is impossible.

\section{Computation and conclusion}

There are 3,617 ordinary products, 963 specified symmetry applications and nine half-angle products in the primary bank. The group screen tests a common sign vector before selecting all fourth paths. Of 3,377,931 groups reaching this screen, 1,440,472 pass sign closure and 1,279,003 also pass the group products. Fourth-choice counts below are after that screen and the other necessary combinatorial conditions. A group and any of its individual extensions must never receive credit for the same rejection.

Read each row from left to right. The columns give complete fourth choices entering individual closure, those passing it, those passing the first individual products, those remaining after fifth-slot tests, those remaining after a second product pass and lastly those still unresolved after all additional proofs. These counts refer to records surviving necessary conditions. Many records may describe the same projected features.

\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular}{@{}lrrrrrr@{}}\toprule
Mode & Fourth & Signs & Products & Fifth & Residual & Left \\
\midrule
00 & 5,047,849 & 1,944,747 & 127,706 & 43,188 & 0 & 0 \\
10 & 6,763,083 & 2,454,947 & 1,593,505 & 166,234 & 156,164 & 0 \\
11 & 31,379 & 5,287 & 933 & 202 & 0 & 0 \\
20 & 103,792 & 32,002 & 22,033 & 1,578 & 386 & 0 \\
21 & 18,916 & 5,999 & 4,683 & 448 & 448 & 0 \\
22 & 0 & 0 & 0 & 0 & 0 & 0 \\
30 & 700 & 32 & 28 & 12 & 12 & 0 \\
31 & 0 & 0 & 0 & 0 & 0 & 0 \\
32 & 0 & 0 & 0 & 0 & 0 & 0 \\
33 & 0 & 0 & 0 & 0 & 0 & 0 \\
34 & 0 & 0 & 0 & 0 & 0 & 0 \\
\midrule
Total & 11,965,719 & 4,443,014 & 1,748,888 & 211,662 & 157,010 & 0 \\
\bottomrule\end{tabular}\end{center}

The 157,010 residual orders occur at 24 mode–start pairs. In modes 10,20,21,30 their repeat sums are 2,1,1,0 respectively. In each case $b+R = 3$. Thus $N \leq  118$ already follows at this point, independently of the previous upper bound. Of the 113 available signed-distance certificates, 78 account for 155,865 orders in this partition. One further product covers 57 orders at 142335415 in mode 10. It uses 194 strict comparisons and eight strict angle inequalities. All powers cancel and the largest weight is 222. The remaining 1,088 orders at 1546246 in mode 10 meet the requirements of distance proof 20 after action 47, reflection $i \mapsto  19- i$ modulo 28. In a separate comparison, among the 56 actions of that proof only action 47 applied to any of these 1,088. Dropping the extra seven on $V$ gave zero applications. For each order the required strict signs were tested individually. Every order has an applicable contradiction.

The final exclusions partition the 157,010 orders into $155{,}865 + 57 + 1{,}088$. A separate implementation reconstructed the required premises from the event records for every order. For 149,397 orders the first four ranks sufficed. The remaining 7,613 required at least one pass over the fifth-position alternatives.

\textbf{Conclusion.} If an arrangement realized at least 118 words, perturbing it as in Section 3 would preserve that threshold. Its sweep would occur in the enumeration of Sections 5–7. Its coordinates would satisfy the necessary sign conditions yet violate one of the certified inequalities in Section 8. Every case has such a contradiction. This gives $M \leq  117$. Section 2 gives $M \geq  117$, proving the theorem.

\section{Verification and scope}

A clean replay of the corrected program matched all 45,240 starts, 4,352 proof records and the digests of all 24 nonempty streams of residual orders. Each of the eleven runs terminated normally and produced an empty list of unresolved cases. A missing file, interrupted run or failure to find a numerical solution supplies no exclusion.

The replay used the same principal enumeration code. Separate checks regenerated all 1,258,896 interval traces and their minimum costs, tested the geometric signs, verified the integer certificates and reconstructed the final premises. The path calculation retained additional candidate words at 10,100 trace keys because it combined minimum cost with a union over histories. This can overestimate the number of available words. It cannot discard a realizable order. A separate fourth-position enumeration covered selected branches only.

One instrumented compiler configuration incorrectly rejected a realizable test arrangement. An isolated test reproduced the failure in 2,316 of 4,760 array writes. Replacing conditional array selection with explicit branches corrected the writes. The result uses only the corrected verifier. It retained all 728 transformed control sweeps at their respective thresholds. These tests check retention of known examples. The exclusion of 118 uses the full search at the original threshold.

The proof depends on the mathematical reduction, the program implementing the enumeration and the exact checks on the certificates. The computation has been replayed and parts have been implemented independently. The argument has yet to undergo independent human review.

\textbf{Contributions and verification.} Joshua Wicoff directed the investigation and managed the project. OpenAI models developed the mathematical arguments, wrote and ran the programs, performed the internal checks and drafted the text. The work is primarily AI-generated and has not undergone human mathematical verification or peer review.

\textbf{Reproducibility.} The accompanying verification package contains the construction in Section 2, the corrected upper-bound programs, exact certificates, expected counts and instructions for a clean run. Original text, figures and tables \textcopyright{} 2026 Joshua Wicoff, \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original code is available under the MIT license. See \url{https://joshuawicoff.com/seven-squares/}.

\section*{References}

Branko Grünbaum. \href{https://doi.org/10.1080/0025570X.1975.11976431}{Venn Diagrams and Independent Families of Sets}. \emph{Mathematics Magazine} 48 (1), 12–23 (1975), §3, item 8.

Khalegh Mamakani and Frank Ruskey. \href{https://arxiv.org/abs/1207.6452}{A New Rose: The First Simple Symmetric 11-Venn Diagram}. arXiv:1207.6452 (2012), pp. 3–4.

John Seamons. \href{https://doi.org/10.5281/zenodo.23288108}{A Venn Diagram of Six Equilateral Triangles}. Zenodo preprint, version 1 (2026). The record description reports the six-square construction and bounds.

Joshua Wicoff. \emph{Membership patterns of seven rectangles}. Unpublished manuscript (2026).

\end{document}